\documentclass[11pt,letterpaper]{article}
\usepackage[left=0.98in,right=0.98in,top=0.98in,bottom=0.96in,headheight=22pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,tikz}
\definecolor{ink}{HTML}{183344}
\definecolor{teal}{HTML}{006865}
\definecolor{wash}{HTML}{E5F4F1}
\definecolor{slate}{HTML}{4B6372}
\definecolor{rust}{HTML}{974119}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
    pdftitle={Nonpolyhedrality and undecidability for tropical homomorphism density profiles},pdfauthor={AI-generated draft for mathematical review}]{hyperref}
\renewcommand{\headrule}{\hbox to\headwidth{\color{teal}\leaders\hrule height .55pt\hfill}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.4ex plus -.5ex minus -.2ex}{.75ex}{\color{ink}\sffamily\bfseries\Large}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-1.8ex plus -.4ex minus -.2ex}{.5ex}{\color{teal}\sffamily\bfseries\large}}
\makeatother
\newtheoremstyle{result}{5pt}{5pt}{\itshape}{}{\color{ink}\sffamily\bfseries}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\heading}[1]{\par{\sffamily\bfseries\color{ink}\fontsize{22}{25}\selectfont\raggedright #1\par}\vspace{4pt}}
\newcommand{\lead}[1]{\textcolor{teal}{\textsf{\textbf{#1.}}}\enspace}
\newcommand{\synopsis}[1]{\begingroup\setlength{\leftskip}{1.15em}\setlength{\rightskip}{1.15em}\small\lead{Abstract}#1\par\endgroup\vspace{1pt}}
\newcommand{\capline}[2]{\par\begingroup\small\color{slate}\textbf{\textsf{#1.}}\enspace #2\par\endgroup}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\!:\!#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\cD}{\mathcal D}

\newcommand{\cU}{\mathcal U}
\newcommand{\cF}{\mathcal F}
\newcommand{\cE}{\mathcal E}
\newcommand{\ti}{\mathrm{ti}}
\newcommand{\KL}{\mathrm D}
\newcommand{\HH}{\mathrm H}

\newcommand{\cone}{\operatorname{cone}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\cl}{\operatorname{cl}}

\newcommand{\ord}{\operatorname{v}}

\begin{document}
\heading{Nonpolyhedrality and undecidability for\\tropical homomorphism density profiles}
\synopsis{We construct seventeen connected simple graphs, each on at most 120 vertices, whose homomorphism density profile has a nonpolyhedral tropicalization. The construction works with any number $n$ of random variables. An exposed face of the resulting cone maps onto the tight almost-entropic cone, and a linear map with integer coefficients lifts entropy vectors back to the face. The same maps prove that testing membership of an integer vector is undecidable when the graph family is part of the input.}

\section{Two consequences of one construction}
The homomorphism density $t(F,G)$ is the probability that a uniformly random map from $V(F)$ to $V(G)$ sends every edge to an edge. If we want to compare products of these probabilities for all hosts $G$, it is natural to take logarithms. How many linear inequalities are needed to capture all the resulting comparisons? For example, the inequality
\[
 t(F_1,G)^2\,t(F_2,G)\ge t(F_3,G)^3
\]
becomes the half-space condition $2z_{F_1}+z_{F_2}-3z_{F_3}\ge0$ on the logarithmic coordinates. Taking the closed conical hull preserves every such linear test.

All graphs here are finite and simple, and hosts have at least one vertex. Write $\ord(F)=|V(F)|$ and $\hom(F,G)=|\Hom(F,G)|$ for the number of homomorphisms. For an ordered finite family $\cU$ of connected graphs, put
\[
 t(F,G)=\frac{\hom(F,G)}{\ord(G)^{\ord(F)}},\qquad
 z(G)=\big(\log t(F,G)\big)_{F\in\cU},\qquad
 \cD(\cU)=\cl\cone\{z(G)\}.
\]
Only hosts positive in every coordinate enter the formula. We use natural logs. The cone consists of limits of finite nonnegative linear combinations. This is the tropicalization of the density profile by Blekherman, Raymond, Singh and Thomas~\cite[Theorem 2.4]{BRST}. The key underlying fact is that the categorical product of hosts multiplies all the densities coordinatewise.

\begin{thm}[Seventeen graphs]\label{mainD}
There are seventeen pairwise nonisomorphic connected simple graphs on at most $120$ vertices for which $\cD(\cU)$ is nonpolyhedral, even over $\RR$.
\end{thm}
\begin{thm}[Recognition]\label{mainU}
There is no algorithm which, given a finite family $\cU$ of connected simple graphs and $z\in\ZZ^{\cU}$, decides whether $z\in\cD(\cU)$.
\end{thm}

The first theorem answers Question~1.1 of~\cite{BRST} in the negative. The family in the second theorem is part of the input. We make no assertion about undecidability for any one fixed family.

\lead{Why seventeen}Four random variables have fifteen nonempty subtuples. We use a graph for each of their entropies, a graph to normalize the measurements and one more to test whether they come from a single joint law. The last graph is what makes the two theorems fit together. It supplies a linear test whose equality set remains meaningful after taking the closure.

\newpage
\section{Background and related work}
\lead{From profiles to cones}The full density profile records simultaneous subgraph statistics, a central object in graph limit theory~\cite{Lov}. Even when the profile is complicated, its multiplicative inequalities can have a short description. Blekherman, Raymond, Singh and Thomas~\cite{BRST} proved rational polyhedrality for complete and star families, including hypergraph versions. Blekherman and Raymond~\cite{BR} developed the corresponding theory for homomorphism numbers and treated paths, among other families. Dasc\u{a}lu and Raymond~\cite{DR} computed a family of almost-stars.

\lead{Which decision problem?}Hatami and Norine~\cite{HN} proved that one cannot decide the validity of arbitrary rational linear inequalities in homomorphism densities. Products are densities of disjoint unions, so polynomial comparisons are included. Blekherman, Raymond and Wei~\cite{BRW} studied polynomial inequalities for weighted graphs. The pure binomial question in~\cite[Question 1.2]{BRST} and~\cite[Problem 3]{BRRW} asks whether an explicitly given linear functional is nonnegative on the log cone. This is membership in its \emph{dual}. Theorem~\ref{mainU} concerns a point of the original cone. It does not settle that validity question.

\lead{Entropy and graph inequalities}Kopparty and Rossman~\cite{KoR} used entropy vectors of random homomorphisms and constructed hosts to bound domination exponents. Li and Szegedy~\cite{LS} used logarithmic inequalities preserved by gluing in their work on Sidorenko's conjecture. Szegedy~\cite{Sz,Sz2} related negative log densities to relative entropy and studied graph limits through ratios of logarithms. Abo Khamis, Kolaitis, Ngo and Suciu~\cite{AK} connected query containment under bag semantics with information inequalities. Their use of relations with prescribed projection sizes is particularly relevant here.

\lead{Representing the columns}The graph algebra of Freedman, Lov\'asz and Schrijver~\cite{FLS} makes multiplication of extension counts into a graph operation. We will also need homomorphisms into specially chosen hosts to respect a partition. Hatami and Norine~\cite[Section 4]{HN} use stringent graphs for a related purpose with induced constraints. For ordinary homomorphisms we use rigidity in the sense of Hell~\cite{Hell}.

\lead{Two inputs from information theory}Zhang and Yeung~\cite{ZY} showed that the Shannon inequalities alone fail to characterize the four-variable entropy region even after closure. Mat\'u\v{s}~\cite{Mat} proved that no finite collection of linear inequalities suffices. In a different direction, following work on matroid representability with K\"uhne~\cite{KY}, Yashfe~\cite{Y} proved that recognizing integer points in the closed entropy region is undecidable when the number of variables varies. The distinction between these two results persists in our graph setting.

\subsection*{A note from Jonathan Noel}
On 5 September 2026, we used AI (OpenAI's ChatGPT 6 Astra Ultra) to discover a proof disproving Blekherman and Raymond's Conjecture~2.14 on the tropicalization of homomorphism \emph{number} profiles. Nimarjeet Bajwa, Richard C.~Brewster and I now understand that proof and are writing it up carefully for publication~\cite{BBN}.

While working on our paper, we became aware of a \href{https://lefttosolve.com/p/arxiv-2108.06377}{post on Left to Solve} reporting another disproof of the same conjecture~\cite{LTS}. If you have also generated a proof, particularly if you think it might be the same proof, we would be glad to hear from you. Please contact us through \href{mailto:noelj@uvic.ca}{noelj@uvic.ca} so that we can compare arguments and coordinate our efforts.

\newpage
\section{What a density can remember}\label{ent}
Put $I=[n]$, $n\ge 1$, and $\mathcal S=2^I\setminus\{\varnothing\}$. We identify a vector $h\in\RR^{\mathcal S}$ with a set function by adjoining $h_\varnothing=0$. If $X=(X_i)_{i\in I}$ has a finite joint distribution, write $X_S=(X_i)_{i\in S}$ and
\[
 h_S=\HH(X_S)=-\sum_x \Pr[X_S=x]\log\Pr[X_S=x],
\]
with $0\log0=0$. This is Shannon entropy~\cite{Sha}. The closure of all such vectors is the \emph{almost-entropic cone} $\cE_n$.

For completeness, independent products add entropy vectors. To scale an entropic $h$ by $\lambda>0$, take $m\ge\lambda$ independent copies and an independent Bernoulli switch of mean $\lambda/m$. Each coordinate records the switch and, when it is on, all $m$ copies of that coordinate. Every nonempty subtuple has entropy $\HH(\text{switch})+\lambda h_S$, which tends to $\lambda h_S$. Taking limits proves that $\cE_n$ is a closed convex cone. In particular its definition is independent of the base of the logarithm.

\subsection{Removing the private parts}
For $a\in\RR^n$, let $m(a)_S=\sum_{i\in S}a_i$. Such functions are called modular. Define
\[
 c_i(h)=h_I-h_{I\setminus\{i\}},\qquad
 \tau h=h-m(c(h)),\qquad
 \cE_n^{\ti}=\{h\in\cE_n:c(h)=0\}.
\]
For an entropy vector, $c_i(h)$ is the uncertainty in $X_i$ left after observing all the other variables. Thus $c_i\ge0$ on $\cE_n$. A vector with $c(h)=0$ is called \emph{tight}. Since $c(m(a))=a$, the map $\tau$ kills every modular function and fixes every tight vector.

The substantial fact is that removing all these private parts at once preserves almost-entropicity. In this notation the decomposition of Mat\'u\v{s} and Csirmaz~\cite[Corollary 2]{MC} is
\begin{equation}\label{tight}
 \tau(\cE_n)=\cE_n^{\ti},\qquad
 \cE_n=\cE_n^{\ti}+m(\RR_{\ge0}^n).
\end{equation}
See also Chan's theory of balanced inequalities~\cite{Bal}. The inclusion of the modular summand is easy to see directly by taking independent variables of prescribed entropies.

\subsection{Why this is the right projection}
Suppose the $S$-coordinates we could measure were $h_S-|S|\log s$ for an unknown host order $s$. This would lose an additive contribution of $\log s$ from each variable, a modular error. Applying $\tau$ recovers exactly $\tau h$. Moreover, to test a \emph{given} vector $h$, we know the numbers $c_i(h)$ separately. This observation will let us recover membership in the full cone from information about its tight part.

For instance, when $n=2$ the three nonempty coordinates of $\tau h$ all equal $h_1+h_2-h_{12}$, the mutual information. Adding independent randomness to just one variable changes the original entropy vector but leaves all three tightened coordinates unchanged. For larger $n$ the tight part can retain much richer information.

\newpage
\section{The graphs and the transfer theorem}
A graph is \emph{rigid} here if its only endomorphism is the identity. Choose a connected rigid graph $H$ on $b$ vertices with a vertex $o$ and distinct neighbours $x_1,\ldots,x_n$. The neighbours need not form an independent set. The existence and effective choice of $H$ are justified below.

Let $r=2^n$. Start with one copy of $H$, called the base. To attach a copy along a nonempty $S\subseteq I$, identify its vertices $x_i$ for $i\in S$ with the corresponding base vertices. Give all its other vertices fresh names, including $o$. Suppress repeated edges. This is the usual gluing of partially labelled graphs~\cite{FLS,Lov}. We will forget all labels afterwards.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Graph & Copies attached to the base & Order\\ \midrule
$H$ & None & $b$\\
$D_S$ & $r$ copies along the same set $S$ & $(r+1)b-r|S|$\\
$M$ & One along each $S\in\mathcal S$ & $rb-\sum_{S\in\mathcal S}|S|$\\
\bottomrule
\end{tabular}
\end{center}
There are $r-1$ nonempty sets, so $M$ contains $r$ copies including the base. Every index appears in $r/2$ nonempty sets. Write
\[
 \cU_n=\big(H,(D_S)_{S\in\mathcal S},M\big),\qquad \cD_n=\cD(\cU_n).
\]

Each graph is connected since every attachment meets the base. There is a homomorphism onto $H$ which sends every copy to $H$ by its template labels. It is unique, since the restriction of any map to each copy is an endomorphism of $H$. An isomorphism between two graphs in the family must therefore preserve all fibre sizes of these maps. The fibre of $o$ has size $1,r+1,r$ in $H,D_S,M$, respectively. In $D_S$ the fibre of $x_i$ has size one exactly when $i\in S$. Thus the $r+1$ graphs are pairwise nonisomorphic.

\subsection{Two linear measurements}
For $z\in\RR^{\cU_n}$ put
\begin{equation}\label{measure}
 \Delta(z)=z_H+\sum_{S\in\mathcal S}z_{D_S}-rz_M,\qquad
 (Az)_S=\frac{(r+1)z_H-z_{D_S}}{r}.
\end{equation}
\begin{thm}[Transfer to densities]\label{transfer}
The functional $\Delta$ is nonnegative on $\cD_n$. The exposed face $\cF_n=\cD_n\cap\ker\Delta$ satisfies
\[
       (\tau A)(\cF_n)=\cE_n^{\ti}.
\]
There is an explicit integral linear map $L$ with $L(\cE_n)\subseteq\cF_n$ and $\tau A L=\tau$ on the entire space of set functions vanishing at $\varnothing$.
\end{thm}
An explicit lift matters here. A statement asserting only the existence of a point on the face would leave an unbounded search over possible preimages in the decision problem.
\newpage
\subsection{The eight-vertex choice for four variables}
The template $H$ has vertex set $\{0,1,\ldots,7\}$ and edge set
\[
 \{02,06,07,13,14,15,16,23,24,27,35,37,46,56\}.
\]
Here $ij$ denotes the unordered pair $\{i,j\}$. We use Hell's graph~\cite{Hell} with the labelling below. Ne\v{s}et\v{r}il~\cite[Figures 3 and 4]{Nes} recounts its history.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,vert/.style={circle,draw=ink,fill=white,inner sep=0pt,minimum size=17pt,font=\small\sffamily\bfseries},marked/.style={vert,draw=teal,fill=wash,text=teal},tag/.style={font=\small\bfseries,text=teal}]
\coordinate (p0) at (0,0);
\coordinate (p2) at (1.8,1.02);
\coordinate (p7) at (1.8,-1.02);
\coordinate (p3) at (3.6,0);
\coordinate (p1) at (5.4,1.02);
\coordinate (p5) at (5.4,-1.02);
\coordinate (p6) at (7.2,0);
\coordinate (p4) at (5.4,2.34);
\draw[ink,line width=.86pt] (p0)--(p2)--(p3)--(p7)--(p0) (p2)--(p7) (p2)--(p4)--(p6)--(p5)--(p3) (p0) .. controls (0,-2.65) and (7.2,-2.65) .. (p6);
\draw[teal,line width=1.35pt] (p3)--(p1)--(p6) (p4)--(p1)--(p5);
\foreach \k in {0,2,7}{\node[vert] at (p\k) {\k};}
\node[vert,fill=ink,text=white] at (p1) {1};
\foreach \k in {3,4,5,6}{\node[marked] at (p\k) {\k};}
\node[tag,above=9pt] at (p3) {$A$};
\node[tag,right=10pt] at (p4) {$B$};
\node[tag,right=10pt] at (p5) {$C$};
\node[tag,right=10pt] at (p6) {$D$};
\node[tag,right=11pt] at (p1) {$o$};
\end{tikzpicture}
\end{center}
\capline{Figure 1}{The centre $o=1$ and its four marked neighbours $(A,B,C,D)=(3,4,5,6)$. For $n=4$ we use these vertices as $x_1,x_2,x_3,x_4$, in that order.}

\begin{lem}\label{rigid}
The identity is the only homomorphism from $H$ to itself.
\end{lem}
\begin{proof}
Call two distinct vertices a pair of \emph{tips} if their common neighbourhood contains an edge. Reading the list above, the pairs and their common neighbourhoods are
\[
 (0,3)\colon\{2,7\},\qquad (3,6)\colon\{1,5\},\qquad (4,5)\colon\{1,6\}.
\]
In particular the tips in each pair are nonadjacent. An endomorphism sends a pair of tips either to a single vertex or to another pair of tips, since the common edge must map to an edge.

The images of $0,3,6$ are distinct. Indeed, $06$ is an edge, and identifying $3$ with either endpoint would make the other pair of tips map to an adjacent pair. The only two tip pairs sharing a vertex meet at $3$. Thus $3$ is fixed and $\{0,6\}$ is preserved. Each of the two common edges $27$ and $15$ maps bijectively onto the corresponding common edge.

If $0,6$ are fixed, the image of $4$ lies in $N(6)=\{0,1,4,5\}$ and must have a neighbour in each of $\{1,5\}$ and $\{2,7\}$, since $4$ is adjacent to $1$ and $2$. Only $4$ qualifies. Its sole neighbours in those pairs are $1$ and $2$, respectively, fixing both of them and then $5$ and $7$.

If $0,6$ are interchanged, the two common edges are interchanged. The image of $4$ must now lie in $N(0)=\{2,6,7\}$ and still meet both pairs. Neither $2$ nor $7$ meets $\{1,5\}$, and $6$ misses $\{2,7\}$. This excludes the interchange.
\end{proof}

\lead{For arbitrary $n$}Chv\'atal, Hell, Ku\v{c}era and Ne\v{s}et\v{r}il~\cite{CHKN} proved that every finite graph is an induced subgraph of a finite rigid graph. Apply this to a star with $n$ leaves and take the component containing the star. Any endomorphism of that component extends by the identity elsewhere, so the component is rigid. We can find a suitable marked graph by enumerating finite connected graphs with marked stars and testing all maps to themselves. The cited theorem guarantees termination.

\newpage
\section{Counting extensions and exposing the face}\label{holder}
Fix a host $G$ on $s$ vertices. All our graphs contain $H$ and map back to it. Consequently all required densities are positive exactly when $N=\hom(H,G)>0$. Assume this and let $P$ be the uniform law on the $N$ maps from $H$ to $G$. For a random map $\phi$ put
\[
 X_i=\phi(x_i),\qquad p_S(y)=P(X_S=y),\qquad f_S(\phi)=p_S(X_S(\phi)).
\]
The number of extensions of a fixed base map $\phi$ to one copy attached along $S$ is exactly $Nf_S(\phi)$. Indeed, we may use any map of the new copy that agrees on the specified images. Agreement at additional vertices is allowed. This is why the computation uses ordinary homomorphisms.

\subsection{A moment and a mixed moment}
Conditional on the base map, the fresh vertices of different copies can be mapped independently. Put $a_S=(\E_P f_S^r)^{1/r}>0$. Summing over the base gives
\begin{align}
 \hom(D_S,G)&=\sum_{\phi}\big(Nf_S(\phi)\big)^r=N^{r+1}a_S^r,\label{DS}\\
 \hom(M,G)&=\sum_{\phi}\prod_{S\in\mathcal S} Nf_S(\phi)
          =N^r\E_P\prod_{S\in\mathcal S} f_S.\label{MM}
\end{align}
For instance, if the images of the marks in $S$ are uniform on $k$ possibilities, then $f_S=1/k$ everywhere, and $a_S=1/k$. In general the moment gives extra weight to the larger fibres.

Let $V_S=f_S/a_S$ and $Z=\E_P\prod_S V_S$. There are $r-1$ normalized factors, each of $L^r(P)$ norm one. Adjoin the constant $1$ as the last factor. H\"older's inequality gives
\[
 0< Z\le \|1\|_r\prod_{S\in\mathcal S}\|V_S\|_r=1 .
\]

\subsection{Where the host order goes}
The two identities among orders that we need are
\[
 b+\sum_S\ord(D_S)=r\ord(M),\qquad (r+1)b-\ord(D_S)=r|S|.
\]
Substituting \eqref{DS} and \eqref{MM} in \eqref{measure} cancels the powers of $N$. The powers of $s$ cancel in $\Delta$ and leave a modular term in $A$. Explicitly,
\begin{equation}\label{basicD}
 \boxed{\quad\Delta(z(G))=-r\log Z\ge0,\qquad
      (Az(G))_S=-\log a_S-|S|\log s.\quad}
\end{equation}
This proves nonnegativity on the closed cone by linearity and continuity. When every $f_S$ is constant, we have equality, and $-\log a_S$ is the entropy of $X_S$. But a point on the face may be a limit of rescaled host vectors for which equality never holds. We address this issue next.

\newpage
\section{Controlling the error at a limiting point}
The following calculation gives one law on all marks, even if their projection fibres have very different sizes. Its error bound is proportional to $\Delta$. That proportionality is important because the coefficients in a conic combination may be arbitrarily large.

For probability laws $Q,P$ on a finite set with $Q$ supported on the support of $P$, write
\[
 \KL(Q\Vert P)=\sum_{\omega:Q(\omega)>0}Q(\omega)\log\frac{Q(\omega)}{P(\omega)}
\]
for the Kullback--Leibler divergence~\cite{KL}. It is nonnegative by Jensen's inequality. Grouping terms by the fibres of a map $X$ writes this divergence as $\KL(Q_X\Vert P_X)$ plus the $Q_X$-average of the conditional divergences. In particular, taking a marginal cannot increase divergence.

\subsection{A common probability law}
Define $P_S$ and $Q$ on the set of base maps by
\[
 \frac{dP_S}{dP}=V_S^r,\qquad
 \frac{dQ}{dP}=\frac{\prod_{T\in\mathcal S}V_T}{Z}.
\]
Both have total mass one. The law $Q$ is the normalized geometric mean of $P$ and the $r-1$ laws $P_S$. Related variational identities occur in logarithmic pooling~\cite{Abbas} and entropy proofs of integral inequalities~\cite{Carlen}. We give the full calculation.

Set $d_*=\KL(Q\Vert P)$, $d_S=\KL(Q\Vert P_S)$, $\beta_S=\KL(Q_{X_S}\Vert P_{X_S})$ and $e_S=\HH_Q(X_S)$. Subtracting the two logarithmic likelihood ratios gives
\[
 d_S-d_*=-r\E_Q\log V_S,\qquad
 d_*=\sum_S\E_Q\log V_S-\log Z.
\]
Sum the first equality over the $r-1$ indices and use the second to get
\begin{equation}\label{divsum}
 d_*+\sum_S d_S=-r\log Z=\Delta(z(G)).
\end{equation}
The cross entropy of the $S$-marginal is $-\E_Q\log f_S=e_S+\beta_S$. Hence
\begin{equation}\label{err}
 e_S+\log a_S=\frac{d_S-d_*}{r}-\beta_S,\qquad
 |e_S+\log a_S|\le (1+1/r)\Delta(z(G)),
\end{equation}
where we used $0\le\beta_S\le d_*$ and \eqref{divsum}. Thus a single entropic vector $e$ approximates all the measurements after removing the host term.

\subsection{Passing to the closed face}
Take $z_k=\sum_j\lambda_{kj}z(G_{kj})\to z\in\cF_n$ with $\lambda_{kj}\ge0$. Use the preceding law for each summand and put $e_k=\sum_j\lambda_{kj} e(G_{kj})\in\cE_n$. By \eqref{basicD} and \eqref{err},
\[
 \|\tau A z_k-\tau e_k\|_\infty
 \le\|\tau\|_{\infty\to\infty}(1+1/r)\Delta(z_k)\longrightarrow 0.
\]
Each $\tau e_k$ lies in $\cE_n^{\ti}$ by \eqref{tight}. This cone is closed, being the intersection of $\cE_n$ with $\ker c$. It follows that $\tau A z\in\cE_n^{\ti}$. We needed no bound on the vectors $e_k$ themselves.

\newpage
\section{Realizing entropy by ordinary graphs}\label{realize}
We now prove the reverse inclusion. First we produce hosts in which the maps of the base are exactly the rows of a finite table. Then we choose tables with uniform marginals whose logarithmic projection sizes approximate prescribed entropies.

\subsection{A graph that represents a relation}
Let $R\subseteq\prod_{i\in I}Y_i$ be a nonempty relation, with $Y_i=\pi_i R$ the set of values used in column $i$. Construct $G_R$ by replacing $o$ with a class of vertices indexed by the rows of $R$, each $x_i$ with a class indexed by $Y_i$, and each other template vertex with a singleton. Keep the classes disjoint and independent.

Above the edge $ox_i$, join the vertex for row $w$ only to the vertex for $w_i$ in the $i$th class. Above every other template edge put all possible edges between its two classes. Add no other edges. In particular, edges among the marks cause no extra restrictions.

\begin{lem}\label{table}
The maps $H\to G_R$ are in bijection with $R$. The images of the marks under a uniform map have the distribution of a uniform row, and
\[
 |R|\le s_R=\ord(G_R)=|R|+\sum_i |Y_i|+b-n-1\le b|R|.
\]
\end{lem}
\begin{proof}
Projection to the template is a homomorphism. Composing it with any $H\to G_R$ gives an endomorphism of $H$, necessarily the identity. The image of $o$ therefore chooses a row. Its incident edges to the marked classes force the entries of that row. All remaining choices are forced by the singletons, and the complete pairs guarantee that every row works. The order bounds follow from $1\le |Y_i|\le |R|$.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1cm,y=.68cm,smallnode/.style={draw=ink,rounded corners=2pt,fill=white,minimum width=1cm,minimum height=.40cm,font=\footnotesize\ttfamily}]
\foreach \r/\t in {0/000,1/011,2/101,3/110} {\node[smallnode] (w\r) at (0,-\r) {\t};}
\node[smallnode,fill=wash] (v0) at (3.2,-.5) {0};
\node[smallnode,fill=wash] (v1) at (3.2,-2.5) {1};
\draw[teal,thick] (w0)--(v0) (w1)--(v0) (w2)--(v1) (w3)--(v1);
\node[align=left,text width=6.2cm,font=\small] at (7.8,-1.5) {Above $ox_1$ each row is adjacent to its first entry. Both entries have two preimages. Above $ox_2$ and $ox_3$ the partition into pairs changes.};
\end{tikzpicture}
\end{center}
\subsection{A first example}
Take the four even-parity binary triples, regarded as a relation on three columns, using an appropriate template. A single coordinate takes two values, each pair takes four, and the full triple takes four. For a uniform row the marginal masses on the values actually attained are
\[
 f_{\{i\}}=\tfrac12,\qquad f_{\{i,j\}}=\tfrac14\quad(i\ne j),\qquad f_I=\tfrac14.
\]
All normalized factors $V_S$ equal one, so the host is on the equality face. Its measurements before tightening are $\log|\pi_S R|-|S|\log s_R$. In this example the entropy vector is already tight, since each coordinate is determined by the other two.

\lead{What uniformity is needed}A uniform row of an arbitrary relation need not project uniformly. For example, projecting the three rows $00,01,10$ onto the first column gives masses $2/3$ and $1/3$. We will ensure uniformity simultaneously for every subset of columns by taking all permutations of one long sample.

\newpage
\section{An integral lift of the entropy cone}
\subsection{Joint type classes}
Let $p$ be a rational joint law on a finite product alphabet, let $h$ be its entropy vector and take $m$ through multiples of a common denominator. The joint type class consists of all words of length $m$ containing symbol $y$ exactly $mp(y)$ times. Regard a word as a tuple of $n$ column words, so this class is a relation $R_m$. This is the method of types~\cite{Types}. Its use for uniform projections is closely related to the work of Chan~\cite{Chan} and Chan and Yeung~\cite{CY}.

For every $S$, projection onto $S$ gives the \emph{entire} type class of the marginal $p_S$. Indeed, start with one projected word and permute its positions to reach any other word of the same type. The same permutation acts bijectively on the joint type class and carries one fibre onto the other. Thus every projection of a uniform row is uniform, and Stirling's formula gives
\begin{equation}\label{type}
 q_{m,S}:=\log|\pi_S R_m|
   =\log\frac{m!}{\prod_y(mp_S(y))!}
   =m h_S+O(\log(m+1)).
\end{equation}
Here $0!=1$ and the alphabet is fixed. In particular $\log|R_m|=q_{m,I}$. By Lemma~\ref{table}, $\log s_{R_m}-q_{m,I}$ lies between $0$ and $\log b$.

\subsection{Keeping all coordinates in the limit}
For $G_{R_m}$ we have $\log N=q_{m,I}$ and $\log a_S=-q_{m,S}$, and $Z=1$. In \eqref{DS} and \eqref{MM} the logarithms of the counts are therefore $(r+1)q_{m,I}-r q_{m,S}$ and $r q_{m,I}-\sum_S q_{m,S}$, respectively. Subtract the order of each graph times $\log s_{R_m}$ and divide by $m$. By \eqref{type}, $z(G_{R_m})/m\to Lh$, where
\begin{equation}\label{lift}
 \begin{aligned}
 (Lh)_H&=(1-b)h_I,\\
 (Lh)_{D_S}&=(r+1-\ord(D_S))h_I-rh_S,\\
 (Lh)_M&=(r-\ord(M))h_I-\sum_{S\in\mathcal S}h_S.
 \end{aligned}
\end{equation}
Every approximant belongs to the face. Rational laws are dense on each finite alphabet and entropy is continuous there. By taking limits first over rational laws and then over entropic vectors, we conclude that $L(\cE_n)\subseteq\cF_n$.

\begin{proof}[Completion of the proof of Theorem~\ref{transfer}]
The coefficients in \eqref{lift} are integers. Direct substitution for an arbitrary set function $h$ gives
\[
 \Delta(Lh)=0,\qquad (ALh)_S=h_S-|S|h_I,\qquad \tau ALh=\tau h.
\]
The order identities following \eqref{MM} give the first two equalities, and modularity gives the third. Thus every tight almost-entropic $h$ is the image of $Lh$ on the face. Section~\ref{holder} proved nonnegativity and the divergence estimate gave the other inclusion.
\end{proof}

\newpage
\section{The two consequences}
\subsection{The seventeen graphs}
Take $n=4$, $r=16$ and the labelled graph of Figure~1. The orders from Section~4 specialize as follows. In the last column we used $\sum_{S\in\mathcal S}|S|=4\cdot8=32$.
\begin{center}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Graph & $H$ & $D_S$ ($|S|{=}1$) & $D_S$ ($|S|{=}2$) & $D_S$ ($|S|{=}3$) & $D_S$ ($|S|{=}4$) & $M$\\
\midrule
Number of graphs &1&4&6&4&1&1\\
Vertices per graph &8&120&104&88&72&96\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{mainD}]
By Mat\'u\v{s}~\cite{Mat}, $\cE_4$ is nonpolyhedral. If $\cE_4^{\ti}$ were polyhedral, then \eqref{tight} would express $\cE_4$ as the sum of two polyhedral cones. Their finite generating sets together would generate $\cE_4$, a contradiction. Thus $\cE_4^{\ti}$ is nonpolyhedral.

If $\cD_4$ were polyhedral, its face $\cF_4$ would be polyhedral, and the linear image of that face would also be polyhedral. By Theorem~\ref{transfer} this image is exactly $\cE_4^{\ti}$. The explicit construction and the fibre argument in Section~4 give the claimed graphs.
\end{proof}

\subsection{A decision procedure would recognize almost-entropic vectors}
\begin{proof}[Proof of Theorem~\ref{mainU}]
Yashfe~\cite[Theorem 1]{Y} proves that there is no algorithm to decide, on input $n$ and an integer vector $h$ indexed by the subsets of $[n]$, whether $h$ is almost entropic. Reject $h_\varnothing\ne0$ immediately and suppress that coordinate thereafter. For $n=0$ the remaining test is vacuous. For $n\ge1$ we claim
\begin{equation}\label{reduction}
 \boxed{\quad h\in\cE_n
 \ \Longleftrightarrow\
 \big(c_i(h)\ge0\text{ for every }i\big)\ \text{and}\ Lh\in\cD_n.\quad}
\end{equation}
The forward implication is monotonicity together with the lift. Conversely, $\Delta(Lh)=0$ holds identically. So if $Lh$ belongs to the cone, it belongs to the exposed face. Theorem~\ref{transfer} gives $\tau h=\tau ALh\in\cE_n^{\ti}$. Adding back the nonnegative modular vector $m(c(h))$ recovers $h\in\cE_n$ by \eqref{tight}.

The signs of the $c_i$ are checked by integer arithmetic. The terminating search after Lemma~\ref{rigid} gives $H$, the gluing instructions give the list $\cU_n$, and \eqref{lift} computes an integer vector from $h$. An algorithm for the stated density problem would now decide Yashfe's problem using at most one call, a contradiction.
\end{proof}

\lead{Scope}No numerical approximation of a logarithm enters the reduction. The limit of the type classes is used to prove \eqref{reduction}, while the actual input to the hypothetical algorithm consists entirely of finite graphs and integers.

\lead{An example of the lift}In the four-variable construction let $h_S=1$ on every nonempty $S$. This is a tight vector, realized by four copies of the same random variable of entropy one. Formula~\eqref{lift} gives the following point, with the four middle entries repeated according to the table above.
\[
 \big((Lh)_H,\ (Lh)_{D_S}\text{ for }|S|=1,2,3,4,\ (Lh)_M\big)
    =(-7,-119,-103,-87,-71,-95).
\]
Indeed every coordinate is $1-\ord(F)$. In particular $(ALh)_S=1-|S|$. Even for this tight input the final application of $\tau$ is needed to recover the original vector.

\newpage
\section*{Checking the construction}
The accompanying archive contains the seventeen edge lists, the marked template, and a Python program using only the standard library. Run \texttt{python3 verify.py} in the extracted directory. The program regenerates every graph in memory and compares the result with the supplied files. Each line after a file's header lists one unordered pair of vertices.

The program checks the following finite facts. It finds the identity as the sole endomorphism of $H$, checks the three common edges in Lemma~\ref{rigid}, tests connectivity, and verifies the projection to $H$ on every edge of each graph. It also compares the seventeen ordered lists of projection-fibre sizes. Uniqueness of projection, proved in Section~4, explains why these lists distinguish the graphs.

The main points for mathematical review are the estimate \eqref{err} under conic limits, the simultaneous uniformity of all projections in \eqref{type}, and the reverse implication in \eqref{reduction}. The finite computations are independent checks of the graphs. They do not verify the arguments about closed cones.

\subsection*{Provenance of this draft}
The proposed arguments were developed in exchanges with ChatGPT and appear in a working draft dated 18 November 2026. ChatGPT prepared this exposition, bibliography and accompanying code on 12 December 2026 at Jonathan Noel's request. He selected the results for this project and supplied the information in the historical note. The statement there about understanding a proof refers specifically to the separate work in preparation~\cite{BBN}. The arguments in the present draft are offered for independent checking and exposition by a project team.

\begingroup\small\raggedright

\endgroup
\end{document}